\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Szekeres's dipole function is a Doppler factor: the shells of a quasi-spherical Szekeres slice as observers in velocity space},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Szekeres's dipole function is a Doppler factor: the shells of a
quasi-spherical Szekeres slice as observers in velocity space}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
In the quasi-spherical Szekeres models each shell of a constant-time
slice carries Möbius data \((P, Q, S)\), and the function
\(E = [(p - P)^2 + (q - Q)^2 + S^2]/2S\) sets both its angular metric
and the dipole that displaces it from its neighbours. We show that \(E\)
is a Doppler factor. Each shell is an observer, a unit timelike vector
of an auxiliary Minkowski space, and the labels \((p, q)\) are the
stereographic coordinates of a fixed reference sky. Then \(E\) divided
by its value for the reference observer is the factor
\(\gamma(1 - \mathbf v\cdot\hat k)\) by which the shell's observer sees
a light ray travelling along \(\hat k\) shifted in frequency. Szekeres's
direction cosines are the aberrated position of that ray on the
observer's sky, and the shell's angular metric is the observer's own
celestial sphere. The dipole \(E'/E = -\vec W\cdot\hat n\) is the
Doppler dipole of the infinitesimal boost from one shell to the next,
whose rapidity per unit \(r\) is \(\lvert\vec W\rvert\). In these terms
the slice is free of shell crossings exactly when the shells' relative
rapidity per e-fold of areal radius is less than one, and the
relabelling freedom of the Szekeres functions is a change of reference
observer.
\end{abstract}

\emph{This note: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322815}{10.5281/zenodo.24322815},
with its verification script (test 603) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The quasi-spherical Szekeres models (Szekeres
1975) are exact dust solutions without symmetry. A constant-time slice
is foliated by round 2-spheres, the shells, whose centres are displaced
from one shell to the next. In the stereographic form the slice is
\[g = \frac{H^2}{1 - k}\,dr^2 + \frac{\Phi^2}{E^2}\,(dp^2 + dq^2), \qquad E = \frac{(p - P)^2 + (q - Q)^2 + S^2}{2S}, \qquad H = \Phi' - \Phi\,\frac{E'}E, \tag{1.1}\]
with \(\Phi\), \(k\), \(P\), \(Q\) and \(S > 0\) functions of \(r\) and
\(' = d/dr\). The derivative \(E'/E\) is a pure dipole on each shell,
vanishing on an equator and extremal at two antipodes, and the condition
\(H > 0\) that the slice be free of shell crossings is a bound on it
(Hellaby and Krasiński 2002; Plebański and Krasiński 2006). Buckley and
Schlegel (2020) and Hellaby and Buckley (2021) embed the slice in flat
four-dimensional space by expanding, shifting, rotating and tilting a
round sphere, and use the embedding to show that adjacent shells rotate
relative to each other.

The author's companion paper {[}MA{]} (Thrussell 2026, \emph{Riemannian
three-manifolds as hypersurfaces of Euclidean four-space: the
realizability operator, its symbol, and its linearisation at the round
sphere}, concept DOI 10.5281/zenodo.23765514, §7) treats metrics
foliated by round spheres. It shows that \((P, Q, S)\) is a point \(V\)
of the hyperboloid model of hyperbolic three-space in a Minkowski space
\(\mathbb R^{1,3}\), that \(E\) is a pairing of \(V\) with a null
vector, and that \(H > 0\) is the condition that \(r \mapsto \Phi V(r)\)
be timelike ({[}MA{]}, Lemma 7.3 and Proposition 7.6).

\textbf{What is new.} This note reads that Minkowski space as one of
observers and light rays. It is the light-cone model of the shell's
sphere, an auxiliary space, and nothing here is a statement about the
spacetime of the Szekeres model. In it, the classical identification of
the Lorentz group with the Möbius group of the celestial sphere (Penrose
1959; Penrose and Rindler 1984) gives Szekeres's functions a direct
meaning:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(E\), divided by its value for a fixed reference observer, is a
  Doppler factor. The direction cosines of the shell are the aberrated
  sky position, and the shell's angular metric is its observer's
  celestial sphere (Proposition 1).
\item
  \(E'/E = -\vec W\cdot\hat n\) is the Doppler dipole of the boost from
  shell to shell (Proposition 2).
\item
  Shell crossing is avoided exactly when the relative rapidity per
  e-fold of areal radius is below one (Corollary 3).
\item
  Relabelling the sky by a Möbius map changes the reference observer and
  nothing else (Remark 4).
\end{enumerate}

The algebra is elementary. The point is the dictionary, which turns the
Szekeres dipole into kinematics that any relativist can picture.

\hypertarget{the-light-cone-model-of-a-shell}{%
\subsection{2. The light-cone model of a
shell}\label{the-light-cone-model-of-a-shell}}

Write a vector of \(\mathbb R^4\) as \(X = (X_0, X_1, X_2, X_3)\), with
the quadratic form
\[\mathcal Q(X) = 4\,(X_0X_3 - X_1^2 - X_2^2) \tag{2.1}\] of signature
\((1, 3)\) and its polarisation \(\mathcal B\), so that
\(\mathcal B(X, X) = \mathcal Q(X)\). In the components
\(T = X_0 + X_3\), \(\mathbf X = (2X_1, 2X_2, X_0 - X_3)\) it is the
Minkowski form \(T^2 - \lvert\mathbf X\rvert^2\). Put
\[V = \frac1{2S}\big(1,\ -P,\ -Q,\ P^2 + Q^2 + S^2\big), \qquad N = \big(1,\ -p,\ -q,\ p^2 + q^2\big). \tag{2.2}\]
Then ({[}MA{]}, Proposition 7.6) \(\mathcal Q(V) = 1\),
\(\mathcal Q(N) = 0\), \(E = \tfrac12\mathcal B(V, N)\), and
\(-\mathcal Q(dV) = (dP^2 + dQ^2 + dS^2)/S^2\). So \(V\) is a
future-pointing unit timelike vector, \(N\) is a null vector whose
direction is labelled by the stereographic coordinate \(z = p + iq\),
and \((P, Q, S)\) is the upper-half-space chart of the hyperboloid
\(\mathcal Q = 1\). The reference observer is \(V_0 = V(0, 0, 1)\), with
Minkowski components \((1, \mathbf 0)\).

The metric \((dp^2 + dq^2)/E^2\) is a unit round sphere for every
\((P, Q, S)\), and at \(P = Q = 0\), \(S = 1\) it is the standard
stereographic sphere \(4(dp^2 + dq^2)/(1 + p^2 + q^2)^2\). We use the
Hermitian form
\(X \leftrightarrow M_X = \bigl(\begin{smallmatrix}X_0 & X_1 + iX_2\\ X_1 - iX_2 & X_3\end{smallmatrix}\bigr)\),
with \(\det M_X = \mathcal Q(X)/4\), on which \(SL(2, \mathbb C)\) acts
by \(M \mapsto AMA^\dagger\) as the proper Lorentz group.

\emph{Checks.} The sphere and its control (\texttt{test\_603} P1); the
four statements of {[}MA{]} Proposition 7.6 and the Minkowski form of
\(\mathcal B\) (\texttt{test\_603} P2).

\hypertarget{the-dictionary}{%
\subsection{3. The dictionary}\label{the-dictionary}}

\textbf{Proposition 1 (\(E\) is a Doppler factor).} \emph{Write
\(V = \gamma(1, \mathbf v)\) in Minkowski components, and let
\(\hat k = \mathbf X_N/T_N\) be the unit propagation direction of the
ray \(N\) in the frame of \(V_0\). Put
\(E_0 = \tfrac12\mathcal B(V_0, N) = (1 + p^2 + q^2)/2\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Doppler.) \(\lvert\mathbf v\rvert < 1\), and}
  \[\frac E{E_0} = \gamma\,\big(1 - \mathbf v\cdot\hat k\big): \tag{3.1}\]
  \emph{the ratio of the ray's frequency measured by \(V\) to that
  measured by \(V_0\).}
\item
  \emph{(Aberration.) Let \(c = P + iQ\) and
  \(A = \bigl(\begin{smallmatrix}\sqrt S & 0\\ \bar c/\sqrt S & 1/\sqrt S\end{smallmatrix}\bigr) \in SL(2, \mathbb C)\).
  Then \(A\) maps \(V\) to \(V_0\), and \(N(p, q)\) to \(S\,N(u, v)\)
  with} \[u = \frac{p - P}S, \qquad v = \frac{q - Q}S.\] \emph{So in the
  rest frame of \(V\) the ray propagates along
  \(\hat k' = (-2u, -2v, 1 - u^2 - v^2)/(1 + u^2 + v^2)\), and
  Szekeres's direction cosines}
  \[\hat n = \Big(\frac{p - P}E,\ \frac{q - Q}E,\ 1 - \frac SE\Big) = -\hat k' \tag{3.2}\]
  \emph{are the point of \(V\)'s celestial sphere at which the ray is
  seen.}
\item
  \emph{(The shell is the observer's sky.)}
  \[\frac{dp^2 + dq^2}{E^2} = \frac{4\,(du^2 + dv^2)}{(1 + u^2 + v^2)^2} = \Big(\frac{E_0}E\Big)^2\,\frac{4\,(dp^2 + dq^2)}{(1 + p^2 + q^2)^2}. \tag{3.3}\]
  \emph{The shell's angular metric, in the common labels \((p, q)\), is
  \(\Phi^2\) times the celestial sphere of its observer; and solid
  angles on it are those of the reference sky divided by the square of
  the Doppler factor (3.1).}
\end{enumerate}

\emph{Proof.} (1) In Minkowski components
\(\gamma = T_V = (1 + P^2 + Q^2 + S^2)/2S\) and
\(1 - \lvert\mathbf v\rvert^2 = \gamma^{-2}\). Since \(\mathcal B\) is
the Minkowski product,
\(\mathcal B(V, N) = \gamma T_N(1 - \mathbf v\cdot\hat k)\) and
\(\mathcal B(V_0, N) = T_N\). (2) \(\det A = 1\), and direct
multiplication gives \(AM_VA^\dagger = \tfrac12 I = M_{V_0}\) and
\(AM_N A^\dagger = S\,M_{N(u, v)}\). The Minkowski components of
\(N(u, v)\) give \(\hat k'\); and \((p - P)/E = 2u/(1 + u^2 + v^2)\),
\(1 - S/E = (u^2 + v^2 - 1)/(1 + u^2 + v^2)\). (3)
\(E(p, q) = S\,E_0(u, v)\) and \(dp^2 + dq^2 = S^2(du^2 + dv^2)\).
\(\square\)

So the labels \((p, q)\) are a fixed reference sky, and each shell views
it from its own velocity. A shell whose observer moves fast relative to
\(V_0\) sees the reference sky aberrated toward its direction of motion,
and its angular metric is that aberrated sky.

\emph{Checks.} (3.1), with \(\lvert\mathbf v\rvert < 1\), for symbolic
\((P, Q, S, p, q)\) (\texttt{test\_603} P3). The action of \(A\), (3.2),
and both forms of (3.3) (\texttt{test\_603} P4).

\hypertarget{the-dipole}{%
\subsection{4. The dipole}\label{the-dipole}}

\textbf{Proposition 2 (the Doppler dipole of the boost from shell to
shell).} \emph{Let \((P, Q, S)\) depend on \(r\), and put
\(\vec W = (P', Q', S')/S\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{In the rest frame of \(V(r)\) reached by \(A(r)\), the vector
  \(V'(r)\) has Minkowski components \((0, -\vec W)\): the shell at
  \(r + dr\) moves relative to the shell at \(r\) with velocity
  \(-\vec W\,dr\), measured in the axes of (3.2). Its rapidity per unit
  \(r\) is \(\lvert\vec W\rvert = \sqrt{-\mathcal Q(V')}\), the speed of
  the curve \(V(r)\) in hyperbolic space.}
\item
  \emph{Szekeres's dipole is its Doppler dipole:}
  \[\frac{E'}E = -\vec W\cdot\hat n. \tag{4.1}\]
\end{enumerate}

\emph{Proof.} (1) is a computation with \(A(r)\); the speed is {[}MA{]}
Proposition 7.6(2). (2) \(E'/E = \mathcal B(V', N)/\mathcal B(V, N)\).
Apply \(A(r)\): the numerator is
\(\mathcal B((0, -\vec W), S\,N(u, v)) = S\,T_{N(u,v)}\,\vec W\cdot\hat k'\)
and the denominator is \(S\,T_{N(u,v)}\), so
\(E'/E = \vec W\cdot\hat k' = -\vec W\cdot\hat n\) by (3.2). \(\square\)

The identity (4.1) is {[}MA{]} Lemma 7.3, the dipole structure of
\(E'/E\) in the Szekeres literature. Proposition 2 gives it its physical
meaning: an observer boosted by \(\delta\mathbf v\) sees a ray arriving
from sky direction \(\hat n\) shifted by
\(\delta\ln\omega = \delta\mathbf v\cdot\hat n\), and here
\(\delta\mathbf v = -\vec W\,dr\).

For the curve \(P = Q = 0\), \(S = e^{wr}\) with \(w > 0\), the rapidity
between the shells at \(r_1 < r_2\) is exactly \(w(r_2 - r_1)\), since
\(\mathcal B(V(r_1), V(r_2)) = \cosh w(r_2 - r_1)\): this family is a
uniformly accelerated sequence of observers.

\emph{Checks.} Part (1) for an arbitrary curve \((P, Q, S)(r)\), and
(4.1) (\texttt{test\_603} P5); the exact rapidity of the exponential
curve (\texttt{test\_603} P5).

\hypertarget{shell-crossing-as-a-rapidity-bound}{%
\subsection{5. Shell crossing as a rapidity
bound}\label{shell-crossing-as-a-rapidity-bound}}

\textbf{Corollary 3.} \emph{\(H = \Phi' + \Phi\,\vec W\cdot\hat n\). Its
minimum over the shell is \(\Phi' - \Phi\lvert\vec W\rvert\), at
\(\hat n = -\vec W/\lvert\vec W\rvert\). So, with \(\eta\) the rapidity
along the curve \(V(r)\) (its arc length on the hyperboloid), on an
interval with \(\Phi > 0\) and \(\Phi' > 0\) the slice has \(H > 0\) on
the whole shell exactly when}
\[\Phi' > \Phi\,\lvert\vec W\rvert, \qquad\text{that is,}\qquad \frac{d\eta}{d\ln\Phi} < 1: \tag{5.1}\]
\emph{the shells' relative rapidity per e-fold of areal radius is less
than one. Where it reaches one, adjacent shells touch, in the single
direction \(\hat n = -\vec W/\lvert\vec W\rvert\). (Beyond a neck, where
\(\Phi' < 0\), the condition \(H < 0\) throughout is
\(\lvert\Phi'\rvert > \Phi\lvert\vec W\rvert\), that is
\(\lvert d\eta/d\ln\Phi\rvert < 1\).)}

\emph{Proof.} (1.1) and (4.1), and
\(\min_{\hat n}\vec W\cdot\hat n = -\lvert\vec W\rvert\). \(\square\)

This is the areal-radius condition of Hellaby and Krasiński (2002) for
the absence of shell crossings (the other condition there, on the mass
function, keeps the density positive and is not a property of the slice
alone), and {[}MA{]} Proposition 7.6 states it as the condition that
\(\Phi V\) be timelike. Two cases fix the picture.

\begin{itemize}
\tightlist
\item
  \textbf{Lemaître--Tolman.} \(P\), \(Q\) and \(S\) constant: one
  observer for every shell, \(E' = 0\), \(H = \Phi'\), and the shells
  are concentric.
\item
  \textbf{Uniform acceleration.} \(\Phi = r\) and \(S = e^{wr}\) with
  \(w > 0\): \(H = 1 + wr\,n_3\), positive on every shell with
  \(wr < 1\) and vanishing at the south pole of the shell \(wr = 1\).
  There \(d\eta/d\ln\Phi = wr\) reaches one.
\end{itemize}

\emph{Checks.} The form of \(H\) and its minimum; the
uniform-acceleration example; the Lemaître--Tolman control
(\texttt{test\_603} P6).

\hypertarget{remarks}{%
\subsection{6. Remarks}\label{remarks}}

\textbf{Remark 4 (relabelling is a change of reference observer).} The
Szekeres functions are defined up to an orientation-preserving Möbius
map of \(z = p + iq\), one map, the same at every \(r\). By §2 such a
map is an element \(A\) of \(SL(2, \mathbb C)\), and it maps every null
vector \(N(z)\) to a multiple of \(N(z')\). Then
\(\lvert dz'/dz\rvert^2/E(V; z')^2 = 1/E(\hat V; z)^2\) with
\(M_{\hat V} = A^{-1}M_VA^{-\dagger}\), which is again of the form
(2.2). So relabelling replaces the curve \(V(r)\) by its image under one
Lorentz transformation, which is a change of reference observer, and
leaves every shell metric unchanged. The geometry of the slice therefore
depends on \((P, Q, S)\) only through the curve \(V(r)\) up to an
isometry of hyperbolic space, together with \(\Phi\) and \(k\). The
Möbius covariance of the Szekeres functions is a change of observer.

\emph{Checks.} An explicit element \(A\) of \(SL(2, \mathbb C)\), not
affine: its action on the labels, the image \(\hat V\), and the
invariance of the shell metric, for symbolic \((P, Q, S, p, q)\)
(\texttt{test\_603} P7).

\textbf{Remark 5 (what the auxiliary space is).} The Minkowski space of
§2 is the light-cone model of each shell's round sphere: its future unit
hyperboloid is the space of round metrics of curvature one in the
conformal class of \(S^2\), and its projectivised null cone is the
sphere itself. It is not the Szekeres spacetime, and its observers are
not the dust. The dictionary says that the way Szekeres's shells are
displaced and relabelled from one to the next is the way a sequence of
observers sees one sky. The embedding of the slice in flat four-space
(Buckley and Schlegel 2020) is a separate geometric fact; in it the
in-plane velocity of the shell's centre is \(\Phi\vec W\) ({[}MA{]},
Proposition 7.4).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result is checked by the script deposited with this
note, test 603, with a run log. The script states its claims before
computing, prints a verdict for each check and exits non-zero on any
failure. It runs 13 checks in about 2 seconds. All arithmetic is exact
symbolic. The statements cited from {[}MA{]} (Lemma 7.3 and Proposition
7.6) are re-checked here as well.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
§2: the sphere \((dp^2 + dq^2)/E^2\); {[}MA{]} Proposition 7.6 & §2 &
\texttt{test\_603} P1 (with the stereographic control), P2 \\
Proposition 1(1) & §3 & \texttt{test\_603} P3 \\
Proposition 1(2)--(3) & §3 & \texttt{test\_603} P4 \\
Proposition 2; the exponential curve & §4 & \texttt{test\_603} P5 \\
Corollary 3; the two cases & §5 & \texttt{test\_603} P6 \\
Remark 4 & §6 & \texttt{test\_603} P7 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\hypertarget{references}{%
\subsection{References}\label{references}}

Buckley, R. G. and Schlegel, E. M. (2020). Physical geometry of the
quasispherical Szekeres models. \emph{Phys. Rev.~D} \textbf{101},
023511. arXiv:1908.02697.

Hellaby, C. and Buckley, R. G. (2021). Rotation, embedding and topology
for the Szekeres geometry. \emph{Phys. Rev.~D} \textbf{103}, 043510.
arXiv:2012.03192.

Hellaby, C. and Krasiński, A. (2002). You can't get through Szekeres
wormholes: or, regularity, topology, and causality in quasispherical
Szekeres models. \emph{Phys. Rev.~D} \textbf{66}, 084011.
doi:10.1103/PhysRevD.66.084011. arXiv:gr-qc/0206052.

Penrose, R. (1959). The apparent shape of a relativistically moving
sphere. \emph{Math. Proc. Camb. Phil. Soc.} \textbf{55}, 137--139.
doi:10.1017/S0305004100033776.

Penrose, R. and Rindler, W. (1984). \emph{Spinors and Space-Time},
vol.~1. Cambridge University Press.

Plebański, J. and Krasiński, A. (2006). \emph{An Introduction to General
Relativity and Cosmology}. Cambridge University Press.

Szekeres, P. (1975). A class of inhomogeneous cosmological models.
\emph{Commun. Math. Phys.} \textbf{41}, 55--64. doi:10.1007/BF01608547.

{[}MA{]} Thrussell, J. (2026). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Concept DOI
10.5281/zenodo.23765514.

\end{document}